\documentclass[11pt]{article}
\usepackage[a4paper,margin=28mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,lmodern,microtype,hyperref}
\hypersetup{colorlinks=true,linkcolor=blue,urlcolor=blue}
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\HH}{\mathbb H}
\newcommand{\RR}{\mathbb R}
\newcommand{\CC}{\mathbb C}
\newcommand{\tr}{\operatorname{Re}\operatorname{tr}}
\newcommand{\HS}{\mathrm{HS}}
\title{Detecting Quaternionic Central Zeros\\from Simultaneous Cohomology Lengths}
\author{requirebuzz}
\date{27 December 2026}
\begin{document}
\maketitle
\begin{abstract}
We give two robust inverse tests at a fixed spectral level in synthetic
arithmetic cohomology. For each integer \(d\ge1\), a finite list of
normalized middle cohomology lengths on cuts of one divisor can be
approximated within \(1/(16d)\) if and only if the level contains a
simple quaternionic central zero of quaternionic dimension at least
\(d\). The first test specifies the edge energies; the second uses only
length measurements with targets \(0\) and \(2\), and never specifies
individual energies. The arithmetic applications use the packet and
interpolation inputs, boundary inertia, and the graph formula of He
and Jian. The underlying block-matrix tests are independent of these
arithmetic inputs.
\end{abstract}

\section{A block inverse test}

A block system consists of matrix algebras \(M_{a_\alpha}(D_\alpha)\),
where \(D_\alpha=\RR,\CC,\HH\). Each block has a positive integer
repetition count \(n_\alpha\). We use the real inner product
\(\langle X,Y\rangle=\tr(X^*Y)\) on each block and the sum inner product
on a direct sum of copies. In these norms the squared Hilbert--Schmidt
norm is the sum of squared absolute values of the entries, including
over \(\HH\). An admissible edge array has the same matrix in each
copy of one block and total squared Hilbert--Schmidt norm one. The
system may be countable. All products and inner products below are
well defined, since each array has finite squared norm and the
operator norm of each block is bounded by its Hilbert--Schmidt norm.

Let \(m=4d\). The left vertices are \(s,s',t,t'\) and the right
vertices are \(a_i,b_i\) for \(1\leq i\leq m\).
The first three left vertices are joined to every right vertex.
The last one is joined only to \(a_1,a_2,a_3\).
Write \(A_j,A'_j,B_j,B'_j\) for the edge arrays from
\(s,s',t,t'\) to \(j\), respectively. For two left and two right
vertices spanning a square define
\[
 X(p,q;j,k)=\langle C_{qj}^{*}C_{pj},\, C_{qk}^{*}C_{pk}\rangle,
\]
where \(C_{pj}\) is the array on the oriented edge \(p\to j\).
Consider the following target values:
\begin{equation}\label{eq:targets}
\begin{aligned}
 X(s,s';a_1,j)&=1 &&(j\ne a_1),\\
 X(t,t';a_1,a_i)&=1 &&(i=2,3),\\
 X(s,t;a_i,b_i)&=1 &&(1\leq i\leq m),\\
 X(s,t;a_i,a_j)&=0 &&(1\leq i<j\leq m).
\end{aligned}
\end{equation}

\begin{theorem}\label{thm:matrix}
The targets in \eqref{eq:targets} can be attained exactly if and only if
the system contains a quaternionic block of dimension at least \(d\)
and repetition count one. The same equivalence holds if each target
may instead be approximated within \(1/(8m)\).
\end{theorem}

\begin{proof}
Suppose first that the designated block exists. In its \(D=\HH\)
space take \(m\) real orthonormal unit columns \(u_i\) by using the
first \(d\) quaternionic coordinate columns and their right multiples
by \(1,\mathbf i,\mathbf j,\mathbf k\). Order them so that the
first three are \(e_1q_i\). Choose arbitrary unit columns \(w_j\) at
the right vertices and \(v_s,v_{s'},v_{t'}\) at the indicated left
vertices. In this block put
\[
 A_j=w_jv_s^*,\qquad A'_j=w_jv_{s'}^*,\qquad B_j=w_ju_i^*
 \quad (j=a_i,b_i),
\]
and put \(B'_{a_i}=w_{a_i}\overline{q_i}v_{t'}^*\) for \(1\leq i\leq3\).
Every tensor component in another block is zero.
The arrays have norm one, \(A_j'^*A_j=v_{s'}v_s^*\) is independent
of \(j\), and \(B_{a_i}'{}^*B_{a_i}=v_{t'}e_1^*\) is independent of
\(i\leq3\). Finally \(B_{a_i}^*A_{a_i}=B_{b_i}^*A_{b_i}=u_i v_s^*\).
Taking the real inner products gives all four lines of
\eqref{eq:targets}.

For the converse put \(\epsilon=1/(8m)\).
Using the first line, cyclicity of the real trace and
Cauchy--Schwarz give, for \(j\ne a_1\),
\[
 1-\epsilon
 \leq \langle A_{a_1}'{}^*A_{a_1},A_j'^*A_j\rangle
 \leq \|A_{a_1}A_j^*\|_{\HS}\,
       \|A'_{a_1}A_j'^*\|_{\HS}
 \leq \|A_{a_1}A_j^*\|_{\HS}.
\]
In particular \(A_{a_1}\) has a singular value at least
\(1-\epsilon\). A largest singular value exists for a countable
system because the array is Hilbert--Schmidt. Its square is greater
than \(1/2\); the total squared norm is one, so it is simple over the
coefficient division ring and cannot occur in a repeated block.
Let \(v\) be a corresponding unit right singular column and
let \(P=vv^*\) in that copy, zero elsewhere. In a right singular
basis with \(v\) first, the sum of all the other squared singular
values is at most \(1-(1-\epsilon)^2\). Consequently
\[
 (1-\epsilon)^2\leq\|A_{a_1}A_j^*\|_{\HS}^2
 \leq \|A_jv\|^2+1-(1-\epsilon)^2.
\]
Thus \(\|A_j(I-P)\|_{\HS}^2\leq4\epsilon\) for all right
vertices, including \(a_1\). The second line of \eqref{eq:targets}
applied to \(B,B'\) gives another rank-one orthogonal projection
\(P'\) in a block of repetition count one, with
\(\|B_{a_i}(I-P')\|_{\HS}^2\leq4\epsilon\) for \(i=1,2,3\).

Put \(Y_i=B_{a_i}^*A_{a_i}\). Its norm is at least
\(1-\epsilon\) by the third line of \eqref{eq:targets}, since
\(\|B_{b_i}^*A_{b_i}\|_{\HS}\leq1\). The fourth line makes
\(|\langle Y_i,Y_j\rangle|\leq\epsilon\) for \(i\ne j\).
For any \(k\) of these arrays, the smallest eigenvalue of their
real Gram matrix is at least \(1-(k+1)\epsilon\).
For one common orthogonal projection the Gram loss is positive
semidefinite with trace equal to the sum of the squared residual
norms. Right multiplication by \(P\) is such a projection.
Since \(B_{a_i}\) has operator norm at most one, each squared loss is
at most \(4\epsilon\). Thus the Gram matrix of the \(m\) arrays
\(Y_iP\) has smallest eigenvalue at least \(1-(5m+1)\epsilon>0\).

For \(i=1,2,3\), projecting further on the left by \(P'\) costs at
most another \(4\epsilon\) each: the norm of \((I-P')B_{a_i}^*\)
is at most \(2\sqrt{\epsilon}\), and \(A_{a_i}P\) has operator norm
at most one. The Gram matrix of these three doubly projected arrays
has smallest eigenvalue at least \(1-28\epsilon>0\).
If \(P,P'\) had different block supports the doubly projected
arrays would vanish. In their common block, with \(P'=ww^*\),
they lie in the real space \(wD_\alpha v^*\), so that
\(\dim_{\RR} D_\alpha\geq3\). This forces \(D_\alpha=\HH\).
The \(m\) independent arrays \(Y_iP\) lie in a real space of dimension
\(4a_\alpha\). Hence \(a_\alpha\geq d\), as required.
\end{proof}

\section{Application to simultaneous cuts}

Use the fixed-level arithmetic frame and the real seam packets
of OpenAI's construction \cite{openai}. We work under its packet
and positive-interpolation inputs, and use the graph formula
of He and Jian \cite{hejian}. In the packet model, one groups
non-self-conjugate spectral indices with their conjugates, and
treats the real and quaternionic self-conjugate central indices
separately. A conjugate orbit with zero multiplicity \(j\) gives
\(j\) complex copies. A real central index of even multiplicity
\(2j\) gives \(j\) real copies. A quaternionic central index of
multiplicity \(j\) gives \(j\) quaternionic copies on a
quaternionic space of half the complex dimension. Indeed the
complexification of a quaternionic matrix doubles the real
trace and squared Hilbert--Schmidt norm. With these conventions
edge energy is the sum of squared norms and a simple cycle
weight is minus twice the sum of the real traces of its
products. In particular a quaternionic block of repetition count
one corresponds exactly to a simple quaternionic central zero.

Put edge energy one and adjusted width zero everywhere. Fix a
mass-one effective unary cut at each vertex before making any
measurements. For a square \(U=\{p,q,j,k\}\), take all cuts
outside \(U\) of one and the same divisor. Write \(h_U\) for its
degree-two cohomology length divided by the positive frame
normalization. These are lengths, not assertions of object
vanishing. The boundary inertia argument in the proof of
OpenAI's forest theorem, before its forest recurrence, applies to
this cut diagram. Either of the two independent color classes
of the active square gives lower bound two and upper bound two
on degrees of positive length. Thus \(h_U\) equals the normalized
Euler length. The Euler characteristic of the cut diagram is
the alternating sum over the unary-cut corners. In the graph
formula only covers leaving every cut vertex unmatched contribute
to this difference. Their matched and cyclic blocks are precisely
covers of \(U\) with the retained widths. With width zero the
two perfect matchings of \(U\) contribute one each, and the
square contributes its cycle weight. Therefore
\begin{equation}\label{eq:length}
 h_U=2-2X(p,q;j,k).
\end{equation}

For the realization direction, isolate one simple central index
using the point separation in the proof of OpenAI's
Corollary 13.11 and finite-level Schur orthogonality.
More explicitly, for the chosen irreducible type \(\rho\) of
complex dimension \(b\) and a prescribed matrix \(X\) commuting
with its quaternionic antiunitary, take the group function
\(g\mapsto b\,\operatorname{tr}_{\CC}(X\rho(g))\).
It is real: \(X\rho(g)\) commutes with that antiunitary.
Schur orthogonality gives the matrix \(X\) at type \(\rho\) and
zero at the other types. Multiply by the real time profile whose
transform is one at the center and zero at all other ordinates;
the construction in the cited proof is real at the center because
the ordinates occur with their negatives. This gives the one-block balanced
packets used in Theorem~\ref{thm:matrix}. OpenAI's positive
interpolation, Theorem 5.13, permits effective seams for the
prescribed packets. Unary polar data restore the given adjusted
widths. The construction assigns all edge packets once; it does
not choose different divisors for different squares.

\begin{corollary}
In the stated arithmetic setup, prescribe normalized degree-two
length zero on the squares in the first three lines of
\eqref{eq:targets}, and length two on those in the fourth line.
A single divisor at the fixed level realizes all these lengths
within \(1/(16d)\), with the widths and energies held exact, if
and only if the level contains a quaternionic simple central
zero of quaternionic dimension at least \(d\). When such a block
exists the lengths can be realized exactly.
\end{corollary}
\begin{proof}
Apply \eqref{eq:length}. An error \(1/(16d)\) in length becomes
an error \(1/(32d)=1/(8m)\) in the square statistic.
Theorem~\ref{thm:matrix} then applies in both directions.
\end{proof}

\section{A test with no prescribed edge energies}

We keep all adjusted widths zero but now regard every edge energy as
unknown. For an induced bipartite graph on two left and two right vertices,
the same cut calculation applies even if some edges are absent. Treating
absent edges as zero matrices, the statistic is
\begin{equation}\label{eq:general}
 H(p,q;j,k)=E_{pj}E_{qk}+E_{pk}E_{qj}-2X(p,q;j,k),
 \qquad E_{pj}=\|C_{pj}\|_{\HS}^2 .
\end{equation}
In particular, a unique perfect matching contributes just the product of
its two energies. The independent-set bounds on positive-length degrees
use the two color classes, not the presence of all four edges.

\begin{theorem}\label{thm:free}
Let \(d\geq1\), and let \(m=\max\{3,4d-3\}\). There is a bipartite
graph on \(2m+5\) vertices and a list of cuts whose target lengths
are all \(0\) or \(2\). At a fixed level with the arithmetic inputs
of Section~2 and width zero, the following are equivalent:
\begin{enumerate}
\item There is a simple quaternionic central zero with quaternionic
dimension at least \(d\).
\item A single divisor realizes every prescribed length exactly.
\item A single divisor realizes every prescribed length to within
\(1/(16d)\).
\end{enumerate}
No edge energies are prescribed. At the block-matrix level the same
equivalence holds with \eqref{eq:general} as the measured statistic and a
quaternionic block of repetition count one in item~1.
\end{theorem}

\begin{proof}
Use left vertices \(A,A',B,B'\), right vertices \(i,\widehat i\)
for \(1\le i\le m\), and one right vertex \(o\).
The rows \(A,B\) meet all \(i,\widehat i\); \(A'\) meets just the
\(i\); \(B'\) meets \(1,2,3,o\). Write \(z=(B',o)\).
Use the four classes of comparisons in \eqref{eq:targets}, with the first
restricted to main columns \(i\), and with the fourth now targeting
length \(2\); the other three target length \(0\). More explicitly the
zero targets are
\[
 (A,A';1,i)\ (2\le i\le m),\quad
 (B,B';1,i)\ (i=2,3),\quad
 (A,B;i,\widehat i)\ (1\le i\le m),
\]
and the original length-two targets are \((A,B;i,j)\) for \(i<j\).
Add length-two targets on \((X,B';j,o)\) for every edge
\(e=(X,j)\) with \(X\ne B'\), on \((A,A';\widehat1,1)\),
and on \((A,B';\widehat1,i)\) for \(i=1,2,3\).
Their graphs have unique perfect matchings, so they measure
\(E_eE_z\), \(E_{A\widehat1}E_{A'1}\), and
\(E_{A\widehat1}E_{B'i}\), respectively. There are
\(\binom m2+7m+5\) measurements in all.

For the exact realization, choose \(m\) real unit vectors in
\(\HH^d\) with Gram matrix \((I_m+\mathbf1\mathbf1^{\mathsf T})/2\).
Its rank is \(m\le4d\), and an orthogonal change of real coordinates
puts the real span of the first three vectors in a quaternionic line.
Use them in the rank-one construction of Theorem~\ref{thm:matrix},
restrict to the indicated edges, and multiply every matrix by
\(2^{1/4}\). Give \(z\) the same energy \(\sqrt2\) as all the other
edges. The first three comparison classes have normalized square
statistic \(1\); the fourth has statistic \(1/2\); all extra
measurements equal \(2\). The arithmetic realization uses the same
one-block interpolation as in Section~2, with all packets assigned
before taking any cuts.

Conversely let \(\eta=1/(16d)\) and \(\rho=\eta/2\le1/32\).
The measurements involving \(z\) imply \(E_z>0\) and give
\(E_e=F(1+\xi_e)\) for \(X\ne B'\), where \(F=2/E_z\)
and \(|\xi_e|\le\rho\). The extra comparison of the two edges
outside \(B'\) gives
\[
 \frac{2(1-\rho)}{(1+\rho)^2}\le F^2\le
 \frac{2(1+\rho)}{(1-\rho)^2},
 \qquad \frac95\le F^2\le\frac{11}{5}.
\]
The remaining three extra measurements then imply
\(6/5\le E_e\le8/5\) for every edge other than \(z\).
Indeed the bounds for the edges outside \(B'\) are
\(\sqrt{9/5}(31/32)\) and \(\sqrt{11/5}(33/32)\);
for the three remaining edges divide
\([2(31/32),2(33/32)]\) by these energy bounds.

A zero comparison has form \(u^2+v^2-2uvx\le\eta\),
where \(u^2,v^2\) are its two matching products and \(x\)
is its unit-normalized square statistic. Here \(x>0\):
otherwise the left side is at least \(2(6/5)^2\).
Completing the square in \(u\) or \(v\) gives
\[
 \max(u^2,v^2)(1-x^2)\le\eta,\qquad
 x^2\ge 1-\eta/(6/5)^2 .
\]
Write \(r=1-\eta/(6/5)^2>1/2\). For a unit-normalized
anchor row comparison, let \(\alpha\) be the leading squared
singular value of its first matrix, \(v\) its corresponding
unit input vector, and \(\beta=\|\widehat C_jv\|^2\) for a
compared matrix normalized to unit norm. The same real-trace
Cauchy--Schwarz and singular-basis argument as above gives
\[
 r\le\|\widehat C_1\widehat C_j^*\|_{\HS}^2
 \le \alpha\beta+(1-\alpha)(1-\beta).
\]
First \(\alpha\ge r\) by the operator norm bound. If \(\beta<r\)
and \(\beta\le1/2\), the right side is at most \(1/2\).
If \(1/2<\beta<r\) it is at most \(\beta\). Hence \(\beta\ge r\).
As in Theorem~\ref{thm:matrix}, each leading direction is attained,
simple, and in a block with repetition count one. Denote the two
rank-one input projections by \(P,P'\), from rows \(A,B\).
For \(Y_i=B_i^*A_i\), projection on the right loses at most
\((8/5)^2(1-r)\le2\eta\) in squared norm, and projection on
the left loses at most \(2\eta\) on the first three columns.
For the third class of zero comparisons Cauchy--Schwarz likewise
gives \(0\le a_i b_i-\|Y_i\|_{\HS}^2\le2\eta\), where \(a_i,b_i\)
are the main energies of the \(A,B\) rows. For instance the normalized
statistic in that class is no larger than
\(\|Y_i\|_{\HS}/\sqrt{a_i b_i}\).

For \(n\) chosen main columns write \(c_i=(a_i+b_i)/2\),
\(p_i=(a_i-b_i)/2\). The real Gram matrix from the length-two
comparisons and the diagonal estimate above is
\[
 G=I_n+cc^{\mathsf T}-pp^{\mathsf T}
       -\mathbf1\mathbf1^{\mathsf T}+E,\qquad
 \|E\|_{\mathrm{op}}\le(2+(n-1)/2)\eta .
\]
Indeed the off-diagonal errors are at most \(\eta/2\) and the
diagonal errors at most \(2\eta\).
Write \(c=F\mathbf1+u\); then
\(\|u\|^2+\|p\|^2\le nF^2\rho^2\). For a unit real column \(v\)
and \(s=\mathbf1^{\mathsf T}v\), completing the square gives
\[
 (Fs+u^{\mathsf T}v)^2-s^2\ge
       -(u^{\mathsf T}v)^2/(F^2-1).
\]
Thus \(cc^{\mathsf T}-\mathbf1\mathbf1^{\mathsf T}-pp^{\mathsf T}
\succeq-3n\rho^2 I_n\), since
\(F^2\max\{1,(F^2-1)^{-1}\}\le9/4\).
With \(h\) of the one-sided projections applied, the Gram loss is
positive semidefinite with trace at most \(2hn\eta\): left and
right projections commute, and the lost squared norms are bounded
by the sum of the two losses. The projected Gram therefore has its
smallest eigenvalue at least
\[
 1-3n\rho^2-\bigl(2+(n-1)/2+2hn\bigr)\eta .
\]
For \(n=3,h=2\) this is at least \(55/1024>0\); for \(n=m,h=1\)
it is positive by \(m\le4d\), as it is at least
\(1-12/(1024d)-(10d+3/2)/(16d)>0\).
The three doubly projected columns force \(P,P'\) to be in the
same quaternionic block, as in Theorem~\ref{thm:matrix}. The \(m\)
independent right-projected columns in it force its quaternionic
dimension \(a\) to obey \(4a\ge m>4(d-1)\). Its repetition count
is one. This proves the converse without fixing the energies.
\end{proof}
\paragraph{Scope and attribution.}
He and Jian supply the general graph formula, stability, and
the bipartite length criterion, and ask about simultaneous cycle
weights in their Section 9. We use their formula and do not
claim these three results as contributions of this note.
OpenAI's recovery corollary determines the full Artin zero divisor
by an infinite sequence of lengths on individual two-axis divisors.
Here the tests use finite sets of simultaneous
measurements on cuts of one divisor and are stable under a specified error. The note
does not prove the existence of arbitrarily large quaternionic
blocks, optimality of the tolerance, or a criterion for object
vanishing outside the length calculation.

\noindent AI tools used: ChatGPT
\end{document}